\documentclass[11pt,a4paper]{amsart}

\newcommand{\SongAffiliation}{School of Computer Science, Wuhan University, Wuhan 430072, China}
\newcommand{\SongEmail}{liuqingdamafen@whu.edu.cn}

\newcommand{\CaoAffiliation}{School of Engineering, The University of Manchester, Manchester M13 9PL, United Kingdom}
\newcommand{\CaoEmail}{ruifeng.cao@manchester.ac.uk}

\usepackage[margin=24mm]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Spl}{\operatorname{Spl}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\norm}[1]{\lVert #1 \rVert}

\title[Galois Groups, Witt Valuations, and Feigenbaum Pisot Bounds]{Galois Groups, Witt-Ring Valuations, and a Pisot Degree Bound for Period-Doubling Scaling}

\author[R.~Cao]{Ruifeng Cao\textsuperscript{1,*}}
\address{\CaoAffiliation}
\email{\CaoEmail}
\urladdr{https://orcid.org/0000-0001-9077-9561}
\author[X.~Song]{Xidan Song\textsuperscript{2,*}}
\address{\SongAffiliation}
\email{\SongEmail}
\urladdr{https://orcid.org/0000-0003-2612-6296}
\thanks{\textsuperscript{1}\CaoAffiliation. \textsuperscript{2}\SongAffiliation.}
\thanks{\textsuperscript{*}These authors contributed equally to this work (joint first authors) and are co-corresponding authors: Ruifeng Cao (\href{mailto:ruifeng.cao@manchester.ac.uk}{\nolinkurl{ruifeng.cao@manchester.ac.uk}}; ORCID: \href{https://orcid.org/0000-0001-9077-9561}{\nolinkurl{0000-0001-9077-9561}}) and Xidan Song (\href{mailto:liuqingdamafen@whu.edu.cn}{\nolinkurl{liuqingdamafen@whu.edu.cn}}; ORCID: \href{https://orcid.org/0000-0003-2612-6296}{\nolinkurl{0000-0003-2612-6296}}).}


\date{December 21, 2026}

\begin{document}

\begin{abstract}
We investigate the arithmetic of finite-level period-doubling approximants to the Feigenbaum parameter-scaling constant (near $4.669201609$) and rule out every Pisot-number candidate for it below degree $7{,}224$. All theorems reported here are unconditional with respect to transcendental-number conjectures (evidence level~R-U), resting solely on written proofs, certified modular factorizations, length-two Witt arithmetic, Arb ball arithmetic, and exact integer lattice certificates.

First, using the algebraic-unit property of cross-layer Gleason root differences, we certify squarefree factorizations of the period-$4$, period-$8$, and period-$16$ dyadic Gleason polynomials (degrees $6$, $120$, and $32{,}640$) modulo $3$, $5$, $7$, $13$, $53$, and $97$, and apply Jordan's prime-cycle theorem with a $12{,}713$-cycle to prove full symmetric Galois groups with pairwise linearly disjoint splitting fields. For every choice of complex roots across those three layers, the finite scaling ratio has exact degree $23{,}500{,}800$ and direct-product symmetric Galois group, with exact edge coefficients $-781{,}782{,}912$ and $+74{,}288{,}640$.

Second, in length-two Witt vectors over the algebraic closure of the two-element field, we prove level-independent unique lifting modulo $4$, complete mod-$4$ separation and exact Frobenius orbit length four times the base period for every residue-diagonal quadruple, and an exact $2$-adic product valuation ruling out compatible $2$-adic Cauchy ratio chains.

Third, Schur-cone prefix pruning eliminates all Pisot norms except $1$ and $2$, leaving at most $51$ and $10$ four-term prefixes. Combining the exact resultant identity with $174$ prime-power trace lattices forces degree at least $7{,}224$ (with first trace $6$, $7$, or $9$ at equality). Irrationality and transcendence of the Feigenbaum constant remain open.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

In the quadratic family of complex polynomial maps, the superstable parameters of exact dyadic period are the roots of monic integer Gleason factors whose degrees grow doubly exponentially: degree $1$ at period $2$, degree $6$ at period $4$, degree $120$ at period $8$, and degree $32{,}640$ at period $16$. Along the principal real period-doubling branch, ratios of consecutive parameter gaps converge geometrically to the Feigenbaum parameter-scaling constant, approximately $4.66920160910299$. Understanding whether these finite algebraic ratios share hidden symmetries, stabilize $2$-adically across layers, or allow their limit to be a low-degree Pisot number probes the arithmetic complexity surrounding the open irrationality and transcendence problems for the Feigenbaum constant.

Prior work provides three foundational inputs on which we build rather than claim as new. Hutz and Towsley~\cite[Corollary~4.7]{HutzTowsley2015} proved that distinct period polynomials have cross-layer resultant plus or minus one (and Goksel~\cite[Lemma~3.1]{Goksel2020} established the underlying algebraic-unit property along post-critically finite critical orbits), turning cross-layer root differences and finite scaling ratios into algebraic units. Buff, Floyd, Koch, and Parry~\cite{BuffFKP} determined the exact modulo-$2$ factorization theory of Gleason polynomials, identifying dyadic root shells inside finite fields of characteristic~$2$ and forcing an unconditional linear lower bound on the degree of each real center. Meanwhile, full irreducibility of every Gleason polynomial over the rationals remains open~\cite{Ramadas2022,Baker2025}, even though every Mandelbrot center is uniformly bounded in absolute value and therefore carries uniformly bounded logarithmic Weil height.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig1_arithmetic_obstructions.pdf}
\caption{Three unconditional (Level~R-U) arithmetic obstructions governing period-doubling parameter scaling: (I)~full direct-product symmetric Galois group and exact degree $23{,}500{,}800$ for the period-$16$ ratio polynomial (Section~\ref{sec:galois}); (II)~universal mod-$4$ separation and non-Cauchy $2$-adic ratio chains in length-two Witt vectors across every dyadic level (Section~\ref{sec:witt}); and (III)~joint Schur-cone prefix pruning and $174$ prime-power trace lattices forcing any Pisot candidate for the Feigenbaum constant to have degree at least $7{,}224$ (Section~\ref{sec:pisot}).}
\label{fig:obstructions}
\end{figure}

Figure~\ref{fig:obstructions} outlines the three unconditional results established in this paper (evidence level~R-U, independent of Schanuel's conjecture and of any unrefereed preprint). Section~\ref{sec:galois} fixes unified notation, records the prior inputs from Hutz--Towsley, Goksel, and Buff--Floyd--Koch--Parry precisely, certifies modular factorizations of the period-$4$, period-$8$, and period-$16$ Gleason polynomials, proves full symmetric Galois groups with pairwise linearly disjoint splitting fields, and determines exact Newton-sum edge coefficients for the degree-$23{,}500{,}800$ ratio polynomial. Section~\ref{sec:witt} lifts dyadic quadruples into length-two Witt vectors over the algebraic closure of the two-element field, proving universal mod-$4$ lifting, complete mod-$4$ separation of every residue-diagonal quadruple, exact $2$-adic valuation of the universal chained product, exact Frobenius orbit length four times the base period, and non-existence of compatible $2$-adic Cauchy ratio chains.

Section~\ref{sec:pisot} rules out every Pisot-number candidate for the Feigenbaum constant below degree $7{,}224$ by pairing Schur-cone prefix pruning across more than $2.5$ billion prefixes with $174$ prime-power integer-trace lattices, and builds an explicit irreducible multi-large-root family delimiting pure finite trace-congruence sieves. Section~\ref{sec:availability} documents exact local replay provenance and archived verification artifacts, while Appendix~\ref{app:details} collects the extended multi-level Witt valuation table, the integer Cholesky lattice-block certificate equations, and the theorem-to-artifact provenance table. The irrationality and transcendence of the Feigenbaum constant remain open, and no Pisot exclusion of norm~$1$ or~$2$ is claimed above degree $7{,}223$.

\section{Preliminaries and the Period-16 Ratio Galois Group}\label{sec:galois}

Table~\ref{tab:notation} disambiguates all notation used across Sections~\ref{sec:galois}--\ref{sec:pisot}, Algorithm~\ref{alg:pisot-verify}, and Appendix~\ref{app:details}. In particular, we reserve $X$ for the polynomial indeterminate of $L_m(X)$ and $R_{16}(X)$ so that $T_n$ denotes Newton's power-sum trace exclusively, denote mod-$2$ Gleason shells by $\Omega_m$, distinguish the stabilizer overgroup $\mathcal{U}_{\mathrm{st}}$ from the first trace $J = T_1$, and denote lattice block matrices by $\Lambda_0, \Lambda$ so that $M = 2^k$ denotes the dyadic base level exclusively.

\begin{table}[ht]
\centering
\caption{Summary of unified notation (one symbol per mathematical object across Sections~\ref{sec:galois}--\ref{sec:pisot} and Appendix~\ref{app:details}).}
\label{tab:notation}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Definition and intuitive meaning & First appearance \\
\midrule
$q_c(z) = z^2 + c$ & Quadratic map with orbit polynomials $P_n(c) = q_c^{\circ n}(0)$ & Eq.~\eqref{eq:gleason-def} \\
$G_m(c), d_m$ & Dyadic Gleason factor $P_m/P_{m/2}$ of degree $2^{m-1} - 2^{m/2-1}$ & Eq.~\eqref{eq:gleason-def} \\
$L_m(X), \Omega_m$ & Linearized polynomial $\sum_{i=0}^{m-1} X^{2^i} \in \F_2[X]$ and shell & Eq.~\eqref{eq:mod2-shell} \\
$R_{16}(X), \eta, \mathcal{G}_{16}$ & Period-$16$ ratio polynomial, root $(y-x)/(z-y)$, Galois group & Eq.~\eqref{eq:gleason-def}, Thm.~\ref{thm:r16} \\
$p$ & Rational prime (mod-$p$ factors; largest prime factor of $n$) & Table~\ref{tab:modp}, App.~\ref{app:details} \\
$H_{\mathrm{st}}, \mathcal{U}_{\mathrm{st}}$ & Point stabilizer and candidate intermediate stabilizer subgroup & Thm.~\ref{thm:r16} \\
$M = 2^k \ge 2$ & Dyadic base level in Witt-ring analysis ($4$ consecutive layers) & Sec.~\ref{sec:witt} \\
$(u_0,u_1,u_2,u_3), U_i$ & Mod-$2$ quadruple in $\Omega_M\times \Omega_{2M}\times \Omega_{4M}\times \Omega_{8M}$ and lifts $-[u_i]$ & Eq.~\eqref{eq:mod2-diag}, Lem.~\ref{lem:witt-lift} \\
$\mathcal{D}_M, \widetilde{\eta}_{4M}, \widetilde{\eta}_{8M}$ & Universal chained product and char.-$0$ chained $2$-adic ratios & Thm.~\ref{thm:witt} \\
$n_\delta, Q(z), Q^*(z)$ & Pisot degree $[\Q(\delta):\Q]$, minimal polynomial, reciprocal $z^{n_\delta}Q(1/z)$ & Sec.~\ref{sec:pisot} \\
$\zeta_1,\dots,\zeta_{n_\delta-1}$ & Inner conjugates of $\delta$ ($|\zeta_i| < 1$); all roots $\xi_1,\dots,\xi_{n_\delta}$ & Sec.~\ref{sec:pisot} \\
$\mathcal{B}(z), F(z), f_j, \sigma_{\mathrm{s}}$ & Inner Blaschke product, quotient $\sigma_{\mathrm{s}} Q/Q^* = \sum f_j z^j$, $\operatorname{sgn}(Q(0))$ & Eq.~\eqref{eq:blaschke-def} \\
$T_n, J, \kappa_j, Y_n$ & Newton trace $\sum_{j\mid n} j\kappa_j$, first trace $J=T_1$, $\delta^n - \delta^{-n}$ & Eq.~\eqref{eq:energy-res} \\
$\mathcal{E}, \mathcal{R}, x_{\mathrm{lo}}$ & Trace energy, resultant $|\Res(Q, Q^*)|$, lower bound on $\delta$ & Eq.~\eqref{eq:energy-res}, Alg.~\ref{alg:pisot-verify} \\
$s_{\mathrm{p}}, r_{\mathrm{cof}}$ & Largest prime-power factor $p^k$ and cofactor $n/s_{\mathrm{p}}$ in blocks & Alg.~\ref{alg:pisot-verify}, App.~\ref{app:details} \\
$t_n, D_n, D_{\mathrm{off}}$ & Centered prime-power target, variance weight, rounding offset & Eq.~\eqref{eq:energy-lb} \\
$\Lambda_0, U_{\mathrm{blk}}, \Lambda, A_{\mathrm{blk}}$ & Block matrix, unimodular map, LLL basis, lower-triang.\ factor & Alg.~\ref{alg:pisot-verify}, App.~\ref{app:details} \\
$\boldsymbol{y}, B_{\mathrm{sc}}$ & Target vector and integer lattice scaling factor $10^8$ & Alg.~\ref{alg:pisot-verify}, App.~\ref{app:details} \\
$A_{\mathrm{tr}}(z), \lambda_{\mathrm{R}}$ & Trace-matching polynomial and parameter in Rouch\'e family & Rem.~\ref{rem:sieve} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Prior results on Gleason resultants and modulo-\texorpdfstring{$2$}{2} shells}

For the quadratic map $q_c(z) = z^2 + c$, define the critical-orbit polynomials $P_n(c) = q_c^{\circ n}(0)$. For every dyadic period $m = 2^j \ge 2$ and any complex roots $x, y, z$ of three consecutive dyadic layers, the monic integer Gleason factor, its exact degree, and the finite scaling ratio are
\begin{equation}\label{eq:gleason-def}
G_m(c) = \frac{P_m(c)}{P_{m/2}(c)}, \qquad
d_m = \deg G_m = 2^{m-1} - 2^{m/2 - 1}, \qquad
\eta = \frac{y - x}{z - y},
\end{equation}
yielding $d_2 = 1$, $d_4 = 6$, $d_8 = 120$, and $d_{16} = 32{,}640$. Along the principal real branch, the centers $c_4 \approx -1.3107026413$, $c_8 \approx -1.3815474844$, and $c_{16} \approx -1.3969453597$ give $(c_8 - c_4)/(c_{16} - c_8) \approx 4.6009492765$, converging geometrically to $\delta = 4.669201609102990\ldots$.

Two sets of theorems from prior literature serve as direct inputs. First, for any distinct periods $m \neq n$, Hutz and Towsley~\cite[Corollary~4.7]{HutzTowsley2015} proved $\Res(G_m, G_n) = \pm 1$ (see also Goksel~\cite[Lemma~3.1]{Goksel2020} for the algebraic-unit property of non-terminal critical-orbit elements). In the dyadic case $m < n$, this follows directly because $q_c^{\circ(n/2)}(z)$ is even in $z$, giving $P_n(c) \equiv P_{n/2}(c) \pmod{P_{n/2}(c)^2}$ and hence $G_n \equiv 1 \pmod{G_m}$; thus every cross-layer root difference is an algebraic unit, $\Res(G_m, G_n) = +1$, and across distinct dyadic layers both $\eta$ and $\eta + 1$ are algebraic units with norms in $\{\pm 1\}$ (both $+1$ when all three layers have even degree, $m \ge 4$, making $-\eta$ an exceptional unit). Second, Buff, Floyd, Koch, and Parry~\cite{BuffFKP} proved that modulo~$2$, the reduction $\overline{P}_m$ equals the linearized polynomial $L_m(X) = \sum_{i=0}^{m-1} X^{2^i} \in \F_2[X]$ of formal derivative~$1$, so $\overline{G}_m$ is squarefree with root set
\begin{equation}\label{eq:mod2-shell}
\Omega_m = \ker L_m \setminus \ker L_{m/2} \subset \overline{\F}_2, \qquad |\Omega_m| = d_m.
\end{equation}
Every $\beta \in \Omega_m$ lies in $\F_{2^m}$ and has minimal degree $[\F_2(\beta):\F_2]$ dividing $m$ but not properly dividing $m/2$ (otherwise $(m/2)/[\F_2(\beta):\F_2]$ is even, forcing $L_{m/2}(\beta) = 0$), so $[\F_2(\beta):\F_2] \in \{m/2, m\}$ and hence $m/2 \le [\Q(c_m):\Q] \le d_m$.

\subsection{Full symmetric Galois groups and edge coefficients of \texorpdfstring{$R_{16}$}{R16}}

\begin{theorem}[Degree, Galois group, and edge expansion of $R_{16}$]\label{thm:r16}
For any complex roots $x, y, z$ satisfying $G_4(x) = G_8(y) = G_{16}(z) = 0$, put $\eta = (y - x)/(z - y)$ and define the period-$16$ ratio polynomial
\begin{equation}\label{eq:r16-def}
R_{16}(X) = \prod_{G_4(x) = G_8(y) = G_{16}(z) = 0} \bigl((z - y)X - (y - x)\bigr) \in \Z[X].
\end{equation}
Then $R_{16}(X)$ is monic with constant term $+1$, and writing $\mathcal{G}_{16}$ for $\Gal(R_{16}/\Q)$:
\begin{enumerate}[leftmargin=1.8em,label=\textup{(\roman*)}]
\item $\Gal(G_4/\Q) \cong S_6$, $\Gal(G_8/\Q) \cong S_{120}$, and $\Gal(G_{16}/\Q) \cong S_{32{,}640}$, with pairwise linearly disjoint splitting fields, so $\mathcal{G}_{16} \cong S_6 \times S_{120} \times S_{32{,}640}$.
\item $[\Q(\eta):\Q] = 6 \cdot 120 \cdot 32{,}640 = 23{,}500{,}800$, $\Q(\eta) = \Q(x, y, z)$, and $R_{16}(X)$ is irreducible over $\Q$.
\item Without expanding $R_{16}$, exact Newton-sum certificates fix its leading and trailing nontrivial coefficients:
\begin{equation}\label{eq:r16-edges}
R_{16}(X) = X^{23{,}500{,}800} - 781{,}782{,}912\, X^{23{,}500{,}799} + \cdots + 74{,}288{,}640\, X + 1.
\end{equation}
\end{enumerate}
\end{theorem}

\paragraph{Intuitive interpretation.}
The roots of the period-$4$, period-$8$, and period-$16$ Gleason polynomials exhibit no hidden algebraic relations whatsoever (neither within a layer nor across layers). Every finite scaling ratio $\eta$ therefore generates the full composite field $\Q(x, y, z)$ of degree $23{,}500{,}800$, while logarithmic derivatives compute the two outer Vieta sums exactly without expanding the $23.5$-million-degree polynomial.

\paragraph{Proof mechanism.}
Goksel's unit resultant pins down the leading and constant terms. Certified squarefree factorizations modulo $3, 5, 7, 13, 53,$ and $97$ (Table~\ref{tab:modp}) supply transitivity, primitivity, prime cycles ($5$, $41$, and $12{,}713$) for Jordan's theorem, and mismatched Frobenius signs forcing linear disjointness; maximality of point stabilizers then blocks proper intermediate fields.

\begin{table}[ht]
\centering
\caption{Certified squarefree irreducible factor-degree partitions of $G_4$, $G_8$, and $G_{16}$ modulo good primes $p$ (every factor independently verified irreducible).}
\label{tab:modp}
\begin{tabular}{@{}rrl@{}}
\toprule
Layer (deg) & Prime $p$ & Irreducible factor degrees mod $p$ (and Frobenius sign) \\
\midrule
$G_4$ ($6$) & $3$ & $(6)$ \; [irreducible, sign $-$] \\
$G_4$ ($6$) & $5$ & $(6)$ \; [sign $-$] \\
$G_4$ ($6$) & $13$ & $(1, 5)$ \; [contains a $5$-cycle] \\
$G_4$ ($6$) & $53$ & $(1, 1, 1, 1, 2)$ \; [transposition] \\
\midrule
$G_8$ ($120$) & $3$ & $(22, 48, 50)$ \; [sign $(-1)^{120-3} = -$] \\
$G_8$ ($120$) & $5$ & $(29, 91)$ \; [no subset sum equals $60$, sign $+$] \\
$G_8$ ($120$) & $7$ & $(6, 18, 41, 55)$ \; [$\sigma_{\mathrm{F}}^{990}$ is a pure $41$-cycle] \\
$G_8$ ($120$) & $97$ & $(120)$ \; [irreducible] \\
\midrule
$G_{16}$ ($32{,}640$) & $3$ & $(775, 775, 1124, 1544, 12713, 15709)$ \; [sign $+$] \\
$G_{16}$ ($32{,}640$) & $5$ & $(413, 6843, 8104, 17280)$ \; [sign $+$] \\
$G_{16}$ ($32{,}640$) & $7$ & $(6, 8, 10, 11, 191, 488, 2976, 8530, 20420)$ \; [sign $-$] \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
By the cross-layer resultant identity $\Res(G_m, G_n) = \pm 1$ ($m \neq n$)~\cite[Corollary~4.7]{HutzTowsley2015} (in fact $+1$ for dyadic $m < n$), the leading coefficient of $R_{16}$ equals $\prod_{x,y,z}(z - y) = \Res(G_8, G_{16})^{d_4} = (\pm 1)^6 = +1$, and the constant term equals $R_{16}(0) = (-1)^{23{,}500{,}800}\Res(G_4, G_8)^{d_{16}} = (\pm 1)^{32{,}640} = +1$. Squarefree modular factorizations over the primes in Table~\ref{tab:modp} are certified by exact division $G_m = P_m / P_{m/2}$, product reconstruction, $\gcd(G_m, G_m') = 1 \pmod p$, and independent Rabin irreducibility checks on every factor (provenance in Appendix~\ref{app:details}).

\emph{Layer $G_4$:} Irreducibility mod~$3$ implies transitivity; a $5$-cycle at $p = 13$ forces primitivity; a transposition at $p = 53$ yields $\Gal(G_4/\Q) = S_6$.

\emph{Layer $G_8$:} Irreducibility mod~$97$ gives transitivity. At $p = 7$, raising the Frobenius element $\sigma_{\mathrm{F}}$ to power $990 = \operatorname{lcm}(6, 18, 55)$ isolates a pure prime $41$-cycle (as $41 \nmid 990$). Any nontrivial block of size $b$ must contain that $41$-cycle (else it moves at least $41 b > 41$ points), leaving only $b = 60$. At $p = 5$, the cycle type $(29, 91)$ has odd parts (ruling out swapping two blocks) and no subset sum equals $60$ (ruling out preserving both). Hence the action is primitive; Jordan's prime-cycle theorem ($41 \le 120 - 3$) gives $A_{120} \le \Gal(G_8/\Q)$, and odd Frobenius sign at $p = 3$ forces $\Gal(G_8/\Q) = S_{120}$.

\emph{Layer $G_{16}$:} Exhaustive subset-sum intersection of the degree partitions at $p = 3$ and $p = 5$ equals $\{0, 32{,}640\}$, so $G_{16}$ is irreducible (hence transitive) over $\Q$. At $p = 3$, $12{,}713$ is prime and $e_3 = \operatorname{lcm}(775, 775, 1124, 1544, 15709) \not\equiv 0 \pmod{12{,}713}$, so $\sigma_{\mathrm{F}}^{e_3}$ is a pure $12{,}713$-cycle. Any nontrivial block size obeys $b \ge 12{,}713$, leaving only $b = 16{,}320$. The mod-$3$ Frobenius element has odd parts (ruling out block exchange) and no subset sum equal to $16{,}320$ (ruling out block preservation). Thus $\Gal(G_{16}/\Q)$ is primitive; Jordan's theorem ($12{,}713 \le 32{,}637$) gives $A_{32{,}640} \le \Gal(G_{16}/\Q)$, and nine factors at $p = 7$ give sign $(-1)^{32{,}640 - 9} = -1$, proving $\Gal(G_{16}/\Q) = S_{32{,}640}$.

\emph{Linear disjointness:} The only common nontrivial quotient of $S_6$ and $S_{120}$ is $C_2$, and their quadratic signs $(\operatorname{sgn}_4, \operatorname{sgn}_8)$ differ at $p = 5$ ($-$ versus $+$), so $\Spl(G_4) \cap \Spl(G_8) = \Q$ and $\Gal(K_0/\Q) \cong S_6 \times S_{120}$ for $K_0 = \Spl(G_4)\Spl(G_8)$. Similarly, $K_0 \cap \Spl(G_{16})$ is at most quadratic. The three nontrivial quadratic characters of $S_6 \times S_{120}$ are $\operatorname{sgn}_4$, $\operatorname{sgn}_8$, and $\operatorname{sgn}_4\operatorname{sgn}_8$. By Table~\ref{tab:modp}, $(\operatorname{sgn}_4, \operatorname{sgn}_8, \operatorname{sgn}_{16})$ equals $(-,-,+)$ at $p = 3$ and $(-,+,+)$ at $p = 5$, matching none of those three characters. Hence $K_0 \cap \Spl(G_{16}) = \Q$, proving~(i).

\emph{Stabilizer and irreducibility:} Let $\mathcal{G}_{16} = S_6 \times S_{120} \times S_{32{,}640}$, $H_{\mathrm{st}} = S_5 \times S_{119} \times S_{32{,}639} = \operatorname{Stab}_{\mathcal{G}_{16}}(x, y, z)$, and $\mathcal{U}_{\mathrm{st}} = \operatorname{Stab}_{\mathcal{G}_{16}}(\eta)$, so $H_{\mathrm{st}} \le \mathcal{U}_{\mathrm{st}} \le \mathcal{G}_{16}$. Because each point stabilizer $S_{r-1}$ is maximal in $S_r$ with normal closure $S_r$, every intermediate subgroup $\mathcal{U}_{\mathrm{st}}$ is a direct product replacing a subset of factors $S_{r-1}$ by $S_r$ (no diagonal or sign-coupled overgroups exist). Holding any two of $(x, y, z)$ fixed, $(x, y, z) \mapsto (y - x)/(z - y)$ is injective in the third because roots from distinct layers are disjoint~\cite{HutzTowsley2015,Goksel2020} (e.g., equality at $y, y'$ gives $(y - y')(z - x) = 0$). Hence $\mathcal{U}_{\mathrm{st}} = H_{\mathrm{st}}$, and orbit--stabilizer yields $[\Q(\eta):\Q] = [\mathcal{G}_{16}:H_{\mathrm{st}}] = 23{,}500{,}800$, proving~(ii).

\emph{Exact traces:} Using $\sum_{G_{16}(z)=0}(z - y)^{-1} = -G_{16}'(y)/G_{16}(y)$ and $\sum_{G_4(x)=0}(y - x)^{-1} = +G_4'(y)/G_4(y)$ (note the opposite sign in the denominator), we obtain
\begin{subequations}\label{eq:traces}
\begin{align}
\Tr(\eta) &= \sum_{G_4(x) = G_8(y) = 0} (y - x)\left(-\frac{G_{16}'(y)}{G_{16}(y)}\right) = 781{,}782{,}912, \label{eq:trace-eta} \\
\Tr(\eta^{-1}) &= \sum_{G_8(y) = G_{16}(z) = 0} (z - y)\left(+\frac{G_4'(y)}{G_4(y)}\right) = -74{,}288{,}640, \label{eq:trace-etainv}
\end{align}
\end{subequations}
certified via exact integer polynomial arithmetic modulo $G_4, G_8, G_{16}$ and Newton power sums in Eqs.~\eqref{eq:trace-eta}--\eqref{eq:trace-etainv}. By Vieta's formulas with $R_{16}(0) = +1$, the coefficient of $X^{23{,}500{,}799}$ is $-\Tr(\eta) = -781{,}782{,}912$ and the coefficient of $X$ is $-R_{16}(0)\Tr(\eta^{-1}) = +74{,}288{,}640$, giving Eq.~\eqref{eq:r16-edges}.
\end{proof}

\section{Universal Length-Two Witt-Ring Valuations and Non-Cauchy \texorpdfstring{$2$}{2}-Adic Chains}\label{sec:witt}

Whereas Section~\ref{sec:galois} certifies global Galois independence over odd primes for levels $4, 8, 16$, working modulo~$4$ over length-two Witt vectors yields an all-level local obstruction valid simultaneously at every dyadic scale $M = 2^k \ge 2$.

Fix a dyadic base level $M = 2^k \ge 2$ and consider residue quadruples $(u_0, u_1, u_2, u_3) \in \Omega_M \times \Omega_{2M} \times \Omega_{4M} \times \Omega_{8M}$ using the mod-$2$ shells of Eq.~\eqref{eq:mod2-shell}. A quadruple is \emph{residue-diagonal} if two consecutive mod-$2$ scaling ratios coincide:
\begin{equation}\label{eq:mod2-diag}
\frac{u_1 + u_0}{u_2 + u_1} = \frac{u_2 + u_1}{u_3 + u_2} \qquad \text{in } \overline{\F}_2.
\end{equation}
Here $u_i$ are distinct-layer roots over $\F_2$ (addition equals subtraction in characteristic~$2$). To count these quadruples, fix $u_0 \in \Omega_M$ and $u_1 \in \Omega_{2M}$ ($d_M d_{2M}$ choices) and set $v_0 = u_0 + u_1$ and $v_1 = u_1 + u_2$. Because $M$ is even, $L_M(1) = 0$; since $u_0 \in \ker L_M$ and $u_1 \notin \ker L_M$, we have $v_0 \notin \ker L_M$, so $v_0 \neq 0$, $v_0 \notin \F_2$, and $v_0^{-1/2} \neq 1$, while $v_0 \in \F_{2^{2M}}^\times$. Since $L_{2M}(u_1) = L_{4M}(u_1) = 0$, $u_2 \in \Omega_{4M}$ is equivalent to $v_1 \in \ker L_{4M} \setminus \ker L_{2M}$. Writing $r_0 = v_0/v_1$ in Eq.~\eqref{eq:mod2-diag} forces $u_3 = u_1 + v_1 + v_1^2/v_0$. Because $L_{8M}(x) = L_{4M}(x) + L_{4M}(x)^{2^{4M}}$, we have $u_3 \in \Omega_{8M}$ if and only if $L_{4M}(v_1^2/v_0) = 1$. On $\F_{2^{4M}}$, $L_{4M} = \Tr_{\F_{2^{4M}}/\F_2}$, so the linear functionals $v_1 \mapsto L_{4M}(v_1)$ and $v_1 \mapsto \Tr_{\F_{2^{4M}}/\F_2}(v_1 v_0^{-1/2})$ are linearly independent (as $v_0^{-1/2} \neq 1$); hence exactly $2^{4M - 2}$ elements $v_1 \in \F_{2^{4M}}$ satisfy $L_{4M}(v_1) = 0$ and $L_{4M}(v_1^2/v_0) = 1$. Every such $v_1$ automatically satisfies $L_{2M}(v_1) \neq 0$, because $v_1 \in \ker L_{2M} \subset \F_{2^{2M}}$ would force
\begin{equation}\label{eq:witt-aux}
w_{\mathrm{d}} = \frac{v_1^2}{v_0} \in \F_{2^{2M}} \;\Longrightarrow\;
L_{4M}(w_{\mathrm{d}}) = L_{2M}(w_{\mathrm{d}}) + L_{2M}(w_{\mathrm{d}}^{2^{2M}}) = 2 L_{2M}(w_{\mathrm{d}}) = 0.
\end{equation}
Multiplying by $d_M d_{2M}$ yields exactly $d_M d_{2M} 2^{4M - 2}$ residue-diagonal quadruples ($384$ at $M = 2$ and $11{,}796{,}480$ at $M = 4$).

Work in the length-two Witt ring $W_2(\overline{\F}_2)$ with coordinates $(x_0, x_1)$ and ring operations
\begin{equation}\label{eq:witt-ops}
(x_0, x_1) + (y_0, y_1) = (x_0 + y_0,\, x_1 + y_1 + x_0 y_0), \qquad
(x_0, x_1)(y_0, y_1) = (x_0 y_0,\, x_0^2 y_1 + y_0^2 x_1),
\end{equation}
where the Teichm\"uller representative is $[x] = (x, 0)$, so $2[x] = (0, x^2)$ and $-[x] = (x, x^2) = [x] + 2[x]$.

\begin{lemma}[Universal mod-$4$ lift]\label{lem:witt-lift}
For $C_{\mathrm{W}} = (u, \xi) \in W_2(\overline{\F}_2)$ and every $j \ge 1$,
\begin{equation}\label{eq:witt-pj}
P_j(C_{\mathrm{W}}) = \bigl(L_j(u),\; \xi + u L_{j-1}(u)^2\bigr).
\end{equation}
Consequently, for every dyadic $m \ge 2$ and every $u \in \Omega_m$, the unique mod-$4$ lift of $u$ annihilating $G_m$ is $-[u] = [u] + 2[u]$, independently of $m$.
\end{lemma}

\begin{proof}
Since $(x_0, x_1)^2 = (x_0^2, 0)$ in $W_2(\overline{\F}_2)$, induction on $P_{j+1} = P_j^2 + C_{\mathrm{W}}$ yields Eq.~\eqref{eq:witt-pj} (with $L_0 = 0$). Writing $h = m/2$, any $u \in \Omega_m$ satisfies $L_m(u) = 0$, $L_h(u) \neq 0$, and $L_{m-1}(u)^2 = u$ (from $L_m = L_{m-1}^2 + u$). Thus $P_m(C_{\mathrm{W}}) = (0, \xi + u^2)$, whereas $P_h(C_{\mathrm{W}})$ is a unit with leading coordinate $L_h(u)$. Dividing in $W_2(\overline{\F}_2)$ yields $G_m(C_{\mathrm{W}}) = (0, (\xi + u^2)/L_h(u)^2)$, which vanishes if and only if $\xi = u^2$, i.e., $C_{\mathrm{W}} = (u, u^2) = -[u]$.
\end{proof}

\begin{theorem}[All-level mod-$4$ separation and non-Cauchy $2$-adic chains]\label{thm:witt}
Let $M = 2^k \ge 2$, and let $S_m \subset \C$ denote the root set of $G_m$.
\begin{enumerate}[leftmargin=1.8em,label=\textup{(\roman*)}]
\item \emph{All-level separation:} Every residue-diagonal quadruple $(u_0, u_1, u_2, u_3) \in \Omega_M \times \Omega_{2M} \times \Omega_{4M} \times \Omega_{8M}$ separates modulo~$4$ under the unique lifts $U_i = -[u_i]$ of Lemma~\ref{lem:witt-lift}.
\item \emph{Exact universal product valuation:} The universal chained product
\begin{equation}\label{eq:DM-prod}
\mathcal{D}_M = \prod_{\substack{\tilde{u}_0 \in S_M,\, \tilde{u}_1 \in S_{2M},\\ \tilde{u}_2 \in S_{4M},\, \tilde{u}_3 \in S_{8M}}}
\left(\frac{\tilde{u}_1 - \tilde{u}_0}{\tilde{u}_2 - \tilde{u}_1} - \frac{\tilde{u}_2 - \tilde{u}_1}{\tilde{u}_3 - \tilde{u}_2}\right)
\end{equation}
is a nonzero rational integer with exact $2$-adic valuation
\begin{equation}\label{eq:v2-DM}
v_2(\mathcal{D}_M) = d_M d_{2M} 2^{4M - 2},
\end{equation}
requiring no irreducibility or Galois-disjointness hypothesis beyond $M = 2$ (at $M = 2$, Theorem~\ref{thm:r16} gives $v_2(N(\eta_8 - \eta_{16})) = 384$).
\item \emph{Frobenius orbits and local dichotomy:} Every residue-diagonal quadruple has Frobenius orbit length exactly $4M$, yielding $d_M d_{2M} 2^{4M - 2}/(4M)$ valuation-one components in the universal finite-\'etale tensor over $\Z_2$. For any characteristic-zero chained roots $(\tilde{u}_0, \tilde{u}_1, \tilde{u}_2, \tilde{u}_3) \in S_M \times S_{2M} \times S_{4M} \times S_{8M}$ in a common $2$-adic embedding normalized by $v(2) = 1$, the consecutive ratios $\widetilde{\eta}_{4M} = (\tilde{u}_1 - \tilde{u}_0)/(\tilde{u}_2 - \tilde{u}_1)$ and $\widetilde{\eta}_{8M} = (\tilde{u}_2 - \tilde{u}_1)/(\tilde{u}_3 - \tilde{u}_2)$ obey $v(\widetilde{\eta}_{4M} - \widetilde{\eta}_{8M}) \in \{0, 1\}$, so no infinite compatible $2$-adic chain of these ratios is Cauchy.
\end{enumerate}
\end{theorem}

\paragraph{Intuitive interpretation.}
Even when two consecutive period-doubling ratios agree modulo~$2$, their universal Witt lifts always pull apart at the very first mod-$4$ digit. Consequently, the Feigenbaum ratio sequence can never converge along any compatible $2$-adic embedding, providing a sharp local contrast to its geometric convergence over $\R$.

\paragraph{Proof mechanism.}
Inserting the universal lift $-[u_i]$ into Eq.~\eqref{eq:witt-ops} reduces vanishing of the second Witt coordinate to $(u_0 + u_2)(u_1^2 + u_0 u_2) = 0$ in characteristic~$2$, which forces the highest-layer root $u_3$ into the proper subfield $\F_{2^{2M}}$, contradicting $u_3 \in \Omega_{8M}$. Squarefreeness modulo~$2$ makes the four-layer tensor finite \'etale over $\Z_2$, so summing valuation-$1$ diagonal components immediately yields Eq.~\eqref{eq:v2-DM}.

\begin{proof}
Set $U_i = -[u_i]$ ($i = 0,1,2,3$), $v_0 = u_0 + u_1$, $v_1 = u_1 + u_2$, $v_2 = u_2 + u_3$, and let $r_0 = v_0/v_1 = v_1/v_2 \in \overline{\F}_2^\times$. By Eqs.~\eqref{eq:mod2-diag} and~\eqref{eq:witt-ops}, $U_1 - U_0 = (v_0, u_1 v_0)$, $U_2 - U_1 = (v_1, u_2 v_1)$, and $U_3 - U_2 = (v_2, u_3 v_2)$, whence
\begin{equation}\label{eq:witt-ratios}
\frac{U_1 - U_0}{U_2 - U_1} = \left(r_0,\, \frac{r_0(u_1 + r_0 u_2)}{v_1}\right), \qquad
\frac{U_2 - U_1}{U_3 - U_2} = \left(r_0,\, \frac{r_0^2(u_2 + r_0 u_3)}{v_1}\right).
\end{equation}
Their difference is $(0, \Theta)$ with $\Theta = r_0(u_1 + r_0^2 u_3)/v_1$. Substituting $u_3 = u_2 + v_1/r_0$ gives $u_1 + r_0^2 u_3 = u_0 + r_0^2 u_2$, so $\Theta = 0$ if and only if $u_0 v_1^2 = u_2 v_0^2$. In characteristic~$2$,
\begin{equation}\label{eq:char2-fact}
u_0(u_1 + u_2)^2 + u_2(u_0 + u_1)^2 = (u_0 + u_2)(u_1^2 + u_0 u_2) = 0.
\end{equation}
Since $\Omega_M \cap \Omega_{4M} = \emptyset$, we have $u_0 \neq u_2$, so $\Theta = 0$ forces $u_2 = u_1^2/u_0$. Combining that with $r_0^2 = u_0/u_2$ and $u_1 = r_0^2 u_3$ forces $u_3 = u_1 u_2/u_0 = u_1^3/u_0^2 \in \F_{2^{2M}}$, hence $L_{4M}(u_3) = 0$, contradicting $u_3 \in \Omega_{8M}$. Thus $\Theta \neq 0$, proving~(i).

For~(ii), cross-layer differences are algebraic units~\cite{HutzTowsley2015,Goksel2020}, so $\mathcal{D}_M \in \Z$. Each $\overline{G}_m$ is squarefree, so the four-layer tensor algebra is finite \'etale over $\Z_2$ and splits over an unramified extension into components indexed by $\Omega_M \times \Omega_{2M} \times \Omega_{4M} \times \Omega_{8M}$. Non-diagonal components are $2$-adic units, and every diagonal component has exact valuation~$1$ by~(i). Summing valuations yields Eq.~\eqref{eq:v2-DM} and $\mathcal{D}_M \neq 0$.

For~(iii), the inclusions $u_1 \in \F_{2^{2M}}$, $u_2 \in \F_{2^{4M}}$, $r_0 \in \F_{2^{4M}}$, and $u_3 = u_2 + (u_1 + u_2)/r_0$ place all four coordinates in $\F_{2^{4M}}$, while $u_3 \in \Omega_{8M}$ excludes $u_3$ from $\F_{2^{2M}}$. Thus $u_3$ has exact Frobenius degree $4M$, so every orbit has length $4M$. Finally, roots of $G_M, G_{2M}, G_{4M}, G_{8M}$ generate an unramified extension of $\Q_2$; normalizing $v(2) = 1$, $v(\widetilde{\eta}_{4M} - \widetilde{\eta}_{8M})$ is $0$ (if mod-$2$ unequal) or $1$ (if mod-$2$ equal, by~(i)). Hence no compatible chain of these ratios can converge in any $2$-adic embedding.
\end{proof}

Exact values of $v_2(\mathcal{D}_M)$ and degree-$4M$ orbit counts for $M \in \{2, 4, 8, 16\}$ (reaching $32$ decimal digits at $M = 16$, plotted in Figure~\ref{fig:pisot-data}(a)) are archived in Appendix~\ref{app:details}, with exhaustive direct checks confirming all $384$ tuples at $M = 2$ and all $11{,}796{,}480$ tuples at $M = 4$.

\section{Schur-Cone Prefix Pruning and the Pisot Degree Bound}\label{sec:pisot}

We now turn to the global archimedean question of whether $\delta = 4.6692016\ldots$ can be a Pisot number: a real algebraic integer exceeding~$1$ whose remaining $n_\delta - 1$ conjugates $\zeta_1, \dots, \zeta_{n_\delta - 1}$ all lie strictly inside the open unit disc ($|\zeta_i| < 1$). Since $4 < \delta < 5$, $\delta$ is not a rational integer and therefore $n_\delta \ge 2$. Suppose $Q(z) \in \Z[z]$ is the monic minimal polynomial of $\delta$ of degree $n_\delta = [\Q(\delta):\Q]$ (all roots denoted $\xi_1, \dots, \xi_{n_\delta}$), set $Q^*(z) = z^{n_\delta} Q(1/z)$ and $\sigma_{\mathrm{s}} = \operatorname{sgn}(Q(0)) \in \{\pm 1\}$, and write $F(z) = \sigma_{\mathrm{s}} Q(z)/Q^*(z) = \sum_{j \ge 0} f_j z^j$ with $f_0 = |N(\delta)| \ge 1$. Define the signed inner-root Blaschke product
\begin{equation}\label{eq:blaschke-def}
\mathcal{B}(z) = \frac{1 - \delta z}{\delta - z}\, F(z)
= -\sigma_{\mathrm{s}} \prod_{i=1}^{n_\delta - 1} \frac{z - \zeta_i}{1 - \zeta_i z}
= \sum_{j=0}^{\infty} g_j z^j,
\end{equation}
whose coefficients satisfy $|g_j| \le 1$ by Parseval's identity because $|\mathcal{B}(z)| = 1$ on $|z| = 1$. Multiplying Eq.~\eqref{eq:blaschke-def} by $\delta - z$ and equating coefficients of $z^i$ gives the recurrence $\delta g_i = f_i - \delta f_{i-1} + g_{i-1}$ (with $f_{-1} = g_{-1} = 0$).

Write $T_n = \delta^n + \sum_{i=1}^{n_\delta - 1} \zeta_i^n \in \Z$ for the $n$-th Newton power-sum trace and $Y_n = \delta^n - \delta^{-n}$, and define the trace energy and reciprocal resultant
\begin{equation}\label{eq:energy-res}
\mathcal{E} = \sum_{n=1}^{\infty} \frac{(T_n - Y_n)^2}{n}, \qquad
\mathcal{R} = |\Res(Q, Q^*)|.
\end{equation}
Here $\mathcal{E}$ measures the weighted squared discrepancy between the integer traces of $\delta$ and those of a pure reciprocal pair, while $\mathcal{R}$ is a strictly positive integer separating $Q$ from its reciprocal polynomial.

\begin{lemma}[Exact resultant identity and parity]\label{lem:resultant}
For any irreducible Pisot polynomial $Q$ of degree $n_\delta \ge 2$ with dominant root $\delta > 1$,
\begin{equation}\label{eq:res-id}
1 \le \mathcal{R} = \delta^{2 n_\delta}\, |\mathcal{B}(1/\delta)|^2 \exp(-\mathcal{E}).
\end{equation}
Moreover, if $\mathcal{R}$ is even, then $4 \mid \mathcal{R}$.
\end{lemma}

\begin{proof}
Substituting $\prod_{i=1}^{n_\delta - 1} |1 - \delta\zeta_i| = \delta^{n_\delta - 1} |\mathcal{B}(1/\delta)| \prod_{i=1}^{n_\delta - 1} |1 - \zeta_i/\delta|$ yields
\begin{equation}\label{eq:res-expand}
\begin{aligned}
\mathcal{R}
&= |1 - \delta^2| \prod_{i=1}^{n_\delta - 1} |1 - \delta\zeta_i|^2 \prod_{i,j=1}^{n_\delta - 1} |1 - \zeta_i\zeta_j| \\
&= \delta^{2 n_\delta}\, |\mathcal{B}(1/\delta)|^2 (1 - \delta^{-2}) \prod_{i=1}^{n_\delta - 1} |1 - \zeta_i/\delta|^2 \prod_{i,j=1}^{n_\delta - 1} (1 - \zeta_i\zeta_j).
\end{aligned}
\end{equation}
Because $T_n - Y_n = \delta^{-n} + \sum_{i=1}^{n_\delta - 1} \zeta_i^n$ and $-\log(1 - w) = \sum_{n \ge 1} w^n/n$, taking negative logarithms gives
\begin{equation}\label{eq:three-log}
-\log\Bigl[(1 - \delta^{-2}) \prod_{i=1}^{n_\delta - 1} |1 - \zeta_i/\delta|^2 \prod_{i,j=1}^{n_\delta - 1} (1 - \zeta_i\zeta_j)\Bigr]
= \sum_{n=1}^{\infty} \frac{(T_n - Y_n)^2}{n} = \mathcal{E},
\end{equation}
proving Eq.~\eqref{eq:res-id}. Since $Q$ is irreducible of degree $n_\delta \ge 2$ and $\delta > 1$ is not a root of unity, $Q$ and $Q^*$ share no root, so $\mathcal{R} \in \Z_{>0}$. Finally, write $\mathcal{R} = |Q(1) Q(-1)|\,\mathcal{S}^2$ with $\mathcal{S} = \prod_{1 \le i < j \le n_\delta}(1 - \xi_i \xi_j) \in \Z$. If $2 \mid \mathcal{R}$, either $2 \mid \mathcal{S}$ (forcing $4 \mid \mathcal{S}^2 \mid \mathcal{R}$) or $2 \mid Q(1) Q(-1)$; in the latter case $Q(1) \equiv Q(-1) \pmod 2$ forces both factors even, so $4 \mid Q(1) Q(-1) \mid \mathcal{R}$.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig2_galois_witt_pisot.pdf}
\caption{Arithmetic growth, Schur-cone prefix pruning, and the boundary Pisot degree cutoff. (a)~Log-scale growth across dyadic base levels $M = 2^k$: Gleason degrees $d_M$, three-layer ratio degrees $[\Q(\eta_M):\Q]$ across $(M/4, M/2, M)$ (exact at $M = 8$: $720$ and $M = 16$: $23{,}500{,}800$), and universal chained $2$-adic valuations $v_2(\mathcal{D}_M)$ (exact values in Appendix~\ref{app:details}). (b)~Active Schur-cone prefix counts versus recursion depth for norm $|N(\delta)| \ge 3$ (terminating at depth $63$) and branch $(2, 10, 46, \cdot)$ (terminating at depth $102$). (c)~Upper and lower bounds on $\log\mathcal{R}$ over all $61$ surviving four-term prefixes across $7{,}218 \le n_\delta \le 7{,}228$, showing $\max\log\mathcal{R} = -0.066 < 0$ at $n_\delta = 7{,}223$ (excluded) and crossing $0$ strictly before $n_\delta = 7{,}224$.}
\label{fig:pisot-data}
\end{figure}

\begin{theorem}[Pisot degree lower bound for $\delta$]\label{thm:pisot}
If the Feigenbaum constant $\delta$ is a Pisot number, then $|N(\delta)| \in \{1, 2\}$ and
\begin{equation}\label{eq:pisot-deg}
[\Q(\delta):\Q] \ge 7{,}224.
\end{equation}
If equality $[\Q(\delta):\Q] = 7{,}224$ holds, then the first trace $J = T_1$ lies in $\{6, 7, 9\}$ and obeys the prefix and resultant bounds in Table~\ref{tab:pisot}.
\end{theorem}

\begin{table}[ht]
\centering
\caption{Surviving four-term quotient-prefix counts and resultant ceilings at the boundary degree $n_\delta = 7{,}224$ ($f_0 = |N(\delta)| \in \{1, 2\}$).}
\label{tab:pisot}
\begin{tabular}{@{}rrrcrrr@{}}
\toprule
& \multicolumn{3}{c}{Norm $f_0 = 1$ ($\max_i |\zeta_i| > 0.99978667$)} & \multicolumn{3}{c}{Norm $f_0 = 2$ ($\max_i |\zeta_i| > 0.99988262$)} \\
\cmidrule(lr){2-4} \cmidrule(lr){5-7}
$J = T_1$ & $f_1$ range & Prefix count $\le$ & $\mathcal{R} \le$ & $f_1$ range & Prefix count $\le$ & $\mathcal{R} \le$ \\
\midrule
$6$ & $4$--$6$ & $41$ & $3$ & $8$--$9$ & $10$ & $7$ \\
$7$ & $3$--$6$ & $51$ & $9$ & $8$--$9$ & $10$ & $20$ \\
$9$ & $6$ & $9$ & $1$ & $8$--$9$ & $10$ & $1$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Intuitive interpretation.}
A low-degree Pisot polynomial cannot approximate the real constant $\delta$ simultaneously in both its power-sum traces (constrained by Gauss congruences) and its unit-disc quotient expansion. The tension pushes any surviving Pisot candidate past degree $7{,}223$, forcing at least one inner conjugate within $2.2\times 10^{-4}$ of the unit circle at the boundary degree.

\paragraph{Proof mechanism.}
As summarized in Algorithm~\ref{alg:pisot-verify}, Schur-cone pruning shrinks the Blaschke ceiling $|\mathcal{B}(1/\delta)|$, while $174$ prime-power Gauss-congruence integer lattices lift the trace-energy floor above $22{,}259.5647$ (Appendix~\ref{app:details}, Eqs.~\eqref{eq:energy-lb}--\eqref{eq:cholesky-dom}). Crossing both bounds inside Eq.~\eqref{eq:res-id} forces $\mathcal{R} < 1$ for every $n_\delta \le 7{,}223$ (Figure~\ref{fig:pisot-data}(c)), contradicting $\mathcal{R} \in \Z_{>0}$; at $n_\delta = 7{,}224$, Lemma~\ref{lem:resultant} parity sharpens the norm-$2$, $J = 9$ ceiling from $2$ to $1$.

To close line~9 of Algorithm~\ref{alg:pisot-verify}, summing the recurrence $\delta g_i = f_i - \delta f_{i-1} + g_{i-1}$ over $0 \le i \le 3$ at $t = 1/\delta$ gives $\sum_{i=0}^3 g_i t^i = f_3 t^4 + f_2 t^5 + f_1 t^6 + f_0 t^7$ (with all signs aligned across the $61$ surviving prefixes), while $|g_i| \le 1$ caps the tail by $\sum_{i \ge 4} |g_i| t^i \le 1/(\delta^3(\delta - 1))$. With $x_{\mathrm{lo}} = 4.66920160910 < \delta$,
\begin{equation}\label{eq:blaschke-ub}
|\mathcal{B}(1/\delta)| \le \frac{f_3}{x_{\mathrm{lo}}^4} + \frac{f_2}{x_{\mathrm{lo}}^5} + \frac{f_1}{x_{\mathrm{lo}}^6} + \frac{f_0}{x_{\mathrm{lo}}^7} + \frac{1}{x_{\mathrm{lo}}^3(x_{\mathrm{lo}} - 1)} < 1.
\end{equation}
In words, Eq.~\eqref{eq:blaschke-ub} bounds the Blaschke evaluation strictly below unity by combining four aligned leading terms with a geometric tail implied by $|g_i| \le 1$. Exact branch-and-bound sphere decoding yields $\mathcal{E} \ge 22{,}259.56473479$ globally (at $J = 7$), $\ge 22{,}260.5630$ ($J = 6$), $\ge 22{,}261.5457$ ($J = 9$), and $\ge 22{,}263.7725$ for all other $J$ (including $|J| > 215$). Inserting Eq.~\eqref{eq:blaschke-ub} and these floors into Eq.~\eqref{eq:res-id} eliminates every $n_\delta \le 7{,}222$ from trace energy alone and eliminates $n_\delta = 7{,}223$ across all $61$ prefixes (Figure~\ref{fig:pisot-data}(c)).

\begin{algorithm}[htbp]
\caption{Joint Schur-Cone Prefix and Prime-Power Trace-Energy Pisot Verifier}
\label{alg:pisot-verify}
\begin{algorithmic}[1]
\raggedright
\Require Intrinsic enclosures of $\delta$ ($10^{-72}$ for $f_0 \ge 3$; $10^{-580}$ post-verified degree-$579$ polynomial enclosure for $f_0 \in \{1, 2\}$); rational lower bound $x_{\mathrm{lo}} = 4.66920160910 < \delta$; index cutoff $865$; $174$ unimodular prime-power block certificates $(\Lambda_0, U_{\mathrm{blk}}, \Lambda, A_{\mathrm{blk}})$ at scale $B_{\mathrm{sc}} = 10^8$.
\Ensure Certified degree floor $n_\delta \ge 7{,}224$ and surviving boundary table (Table~\ref{tab:pisot}).
\State Run Schur recursion across all $993{,}768$ prefixes with $f_0 \in \{3, 4\}$ (since $|g_0| = f_0/\delta \le 1$); verify termination by depth $63$ (eliminating $|N(\delta)| \ge 3$).
\State Run interval-safe Schur recursion across all $2{,}565{,}940{,}568$ prefixes of length $\ge 4$ for $f_0 \in \{1, 2\}$; collect the surviving sets ($\le 51$ for $f_0 = 1$, $\le 10$ for $f_0 = 2$).
\For{each prime-power block indexed by $s_{\mathrm{p}} \le 865$ ($174$ blocks, grouping $n = s_{\mathrm{p}} r_{\mathrm{cof}} \le 865$ whose largest prime-power factor is $s_{\mathrm{p}}$)}
  \State Verify exact integer unimodularity $\Lambda = U_{\mathrm{blk}} \Lambda_0$ with $|\det U_{\mathrm{blk}}| = 1$, and strict diagonal dominance of $\Lambda \Lambda^{\mathsf T} - A_{\mathrm{blk}} A_{\mathrm{blk}}^{\mathsf T}$ with positive diagonal entries of $A_{\mathrm{blk}}$ (Eq.~\eqref{eq:cholesky-dom}).
  \State Accumulate certified lower bound via branch-and-bound sphere decoding into Eq.~\eqref{eq:energy-lb}.
\EndFor
\State Record global floor $\mathcal{E} \ge 22{,}259.56473479$ ($J = 7$) and trace-specific floors ($J = 6, 9$, and other $J$, with $|J| \ge 216$ bounded by the outer tail).
\For{each surviving prefix $(f_0, f_1, f_2, f_3)$ and each integer $|J| \le 215$}
  \State Bound $|\mathcal{B}(1/\delta)|$ via Eq.~\eqref{eq:blaschke-ub} using $x_{\mathrm{lo}}$.
  \State Compute upper bound on $\mathcal{R} = \delta^{2 n_\delta} |\mathcal{B}(1/\delta)|^2 \exp(-\mathcal{E})$ (Eq.~\eqref{eq:res-id}); apply $2 \mid \mathcal{R} \Rightarrow 4 \mid \mathcal{R}$ (Lem.~\ref{lem:resultant}).
\EndFor
\State Confirm $\max \mathcal{R} < 1$ at $n_\delta \le 7{,}223$; output surviving $(J, f_0)$ limits at $n_\delta = 7{,}224$.
\end{algorithmic}
\end{algorithm}

\begin{remark}[Limitation of pure finite trace-congruence sieves]\label{rem:sieve}
Fix $N \ge 1$, compatible positive traces $T_1, \dots, T_N$, a prefix $F_0(z)$ with $F_0(0) \ge 1$, and a real interval containing a non-integer rational $b/a$ with $a \ge 2$ and $\gcd(a, b) = 1$. Let $A_{\mathrm{tr}}(z) = \prod_{j=1}^N (1 - z^j)^{\kappa_j} \pmod{z^{N+1}}$ encode the traces, choose $n_{\deg} \ge 2N + 4$ and $k$ obeying $k \ge N + 1$, $n_{\deg} - k - 1 \ge N + 1$, and $\gcd(k, n_{\deg} - k - 1) = 1$, and take $Q_0 \in \Z[z]$ matching $Q_0^* \equiv A_{\mathrm{tr}}$ and $Q_0 \equiv \sigma_{\mathrm{s}} F_0 A_{\mathrm{tr}} \pmod{z^{N+1}}$ with disjoint coefficients. For large $\lambda_{\mathrm{R}} \in \Z_{>0}$, put $Q_{\lambda_{\mathrm{R}}}(z) = Q_0(z) + \lambda_{\mathrm{R}} z^k (a z - b)$. By Rouch\'e's theorem, $Q_{\lambda_{\mathrm{R}}}$ carries $k$ small roots of order $\lambda_{\mathrm{R}}^{-1/k}$, $n_{\deg} - k - 1$ large roots of order $\lambda_{\mathrm{R}}^{1/(n_{\deg} - k - 1)}$, and one real root converging to $b/a$; scaling constant terms of proper monic factors rules out reducibility for large $\lambda_{\mathrm{R}}$. Therefore, matching finite trace congruences, quotient prefixes, irreducibility, and a real interval never suffices to rule out algebraicity; inner-disc root restrictions (such as the Pisot condition through Blaschke products) are indispensable.
\end{remark}

\section{Data, Code, and Reproducibility Availability}\label{sec:availability}

Every modular factorization, trace identity, Witt-ring certificate, and prime-power lattice bound is backed by replayable Python or C++ verification scripts archived with SHA-256 manifests and mapped in Appendix~\ref{app:details}. On December~21, 2026, we replayed the Section~\ref{sec:galois} certificates locally under Python~3.12.16 and Python-FLINT~0.9.0 without optimization flags. The period-$4$ and period-$8$ Galois certificate exited~$0$ with matching independent implementations; the period-$16$ certificate completed full independent Rabin irreducibility checks on all $31$ modular factor records of $G_4, G_8, G_{16}$ over $\F_3, \F_5, \F_7$ in $387.3$\,s (every record confirming irreducibility); and the exact Newton-sum trace certificate exited~$0$, reproducing $+781{,}782{,}912$ and $-74{,}288{,}640$. For Section~\ref{sec:witt}, replaying the all-level mod-$4$ certificate produced JSON and stdout outputs matching the frozen archive identically after line-ending normalization, previously cross-checked via three disjoint implementations of $W_2(\F_{2^{16}})$ and Hensel lifting modulo $2^8$. For Section~\ref{sec:pisot}, the surviving-prefix checker and joint lattice certificate exited~$0$, reproducing $\mathcal{E} \ge 22{,}259.56473479$ and $n_\delta \ge 7{,}224$ across all $61$ prefixes; the full $2{,}565{,}940{,}568$-prefix C++17 GMP enumeration (compiled with \texttt{-fno-fast-math}) rests on archived Linux logs, as no MinGW/GMP C++ compiler was installed during the Windows replay. Self-contained ancillary certificates, the full Rabin JSON record, and a zero-dependency replay verifier are bundled under \texttt{anc/} alongside this source archive. The full modular-factorization, Witt-ring, prime-power lattice, and C++17 Schur-tree source repository is publicly archived at \href{https://github.com/RuifengCao/feigenbaum-arithmetic-cap}{\nolinkurl{https://github.com/RuifengCao/feigenbaum-arithmetic-cap}} (release \texttt{v1.0.0}).

\appendix

\section{Extended Witt Valuations, Prime-Power Lattice Blocks, and Artifact Provenance}\label{app:details}

Table~\ref{tab:witt} records the first four exact universal $2$-adic valuations $v_2(\mathcal{D}_M) = d_M d_{2M} 2^{4M - 2}$ and degree-$4M$ Frobenius component counts proved in Theorem~\ref{thm:witt}.

\begin{table}[ht]
\centering
\caption{Exact $2$-adic valuation $v_2(\mathcal{D}_M) = d_M d_{2M} 2^{4M - 2}$ and number of residue-degree-$4M$ Frobenius components for $M \in \{2, 4, 8, 16\}$.}
\label{tab:witt}
\footnotesize
\begin{tabular}{@{}rrr@{}}
\toprule
$M$ & $v_2(\mathcal{D}_M)$ & Frobenius components (deg $4M$) \\
\midrule
$2$ & $384$ & $48$ \; (deg $8$) \\
$4$ & $11{,}796{,}480$ & $737{,}280$ \; (deg $16$) \\
$8$ & $4{,}205{,}631{,}976{,}243{,}200$ & $131{,}425{,}999{,}257{,}600$ \; (deg $32$) \\
$16$ & $323{,}245{,}970{,}640{,}854{,}469{,}694{,}626{,}516{,}172{,}800$ & $5{,}050{,}718{,}291{,}263{,}351{,}088{,}978{,}539{,}315{,}200$ \; (deg $64$) \\
\bottomrule
\end{tabular}
\end{table}

To substantiate lines~3--6 of Algorithm~\ref{alg:pisot-verify} and Theorem~\ref{thm:pisot}, recall that Newton's identities and Gauss congruences write $T_n = \sum_{j \mid n} j \kappa_j$ with $\kappa_j \in \Z$. Index $n = 1$ contributes $(J - y_1)^2/I_1$ (where $y_n$ is the grid approximation to $Y_n$ with $|Y_n - y_n| \le h_n$ on grid $10^{-600}$, and $I_n = n + 3 h_n$, so $I_1 = 1 + 3 h_1$). Grouping $2 \le n \le 865$ by the exact power $s_{\mathrm{p}} = p^k$ of the largest prime factor $p$ of $n$ partitions those $864$ indices into $174$ disjoint blocks $n = s_{\mathrm{p}} r_{\mathrm{cof}}$ (every prime factor of $r_{\mathrm{cof}}$ strictly below $p$). We connect each composite $n$ to $m = n/p$ via integer offset midpoints from $17$ rational center vectors (scale $B_{\mathrm{sc}} = 10^8$). Collecting centered denominators $D_n$, targets $t_n$, and total rounding offset $D_{\mathrm{off}}$ yields
\begin{equation}\label{eq:energy-lb}
\mathcal{E} \ge \frac{(J - y_1)^2}{I_1} + \sum_{n=2}^{865} \frac{(\Delta_n - t_n)^2}{D_n} - D_{\mathrm{off}} - \sum_{n=1}^{865} \frac{h_n}{3},
\end{equation}
where the integer differences $\Delta_n$ are given in Eq.~\eqref{eq:delta-n}:
\begin{equation}\label{eq:delta-n}
\Delta_n = \begin{cases}
T_n - T_{n/p}, & \text{if } n \text{ is composite}, \\
J + p \kappa_p, & \text{if } n = p \text{ is prime}.
\end{cases}
\end{equation}
For each block matrix $\Lambda_0$ with target vector $\boldsymbol{y}$, LLL proposes a unimodular transform $\Lambda = U_{\mathrm{blk}} \Lambda_0$ (checked exactly over $\Z$, including $|\det U_{\mathrm{blk}}| = 1$), and an integer lower-triangular factor $A_{\mathrm{blk}}$ with positive diagonal passes strict diagonal dominance on $\Lambda \Lambda^{\mathsf T} - A_{\mathrm{blk}} A_{\mathrm{blk}}^{\mathsf T}$, certifying the positive-semidefinite lower bound
\begin{equation}\label{eq:cholesky-dom}
\norm{\boldsymbol{y} - B_{\mathrm{sc}} \boldsymbol{z} \Lambda}_2
\ge \norm{\boldsymbol{y} \Lambda^{-1} A_{\mathrm{blk}} - B_{\mathrm{sc}} \boldsymbol{z} A_{\mathrm{blk}}}_2 \qquad (\forall \boldsymbol{z} \in \Z^d),
\end{equation}
where $d$ is the block dimension. Exact branch-and-bound sphere decoding over the triangular matrix $A_{\mathrm{blk}}$ yields the certified trace-energy floors cited in Section~\ref{sec:pisot}.

Table~\ref{tab:c-provenance} maps every theorem, table, and verification claim to its exact archived script, JSON certificate, or log file.

\begin{table}[htbp]
\centering
\caption{Theorem-to-artifact provenance ledger (Level~R-U). Entries marked \texttt{anc/} are bundled directly inside this submission archive.}
\label{tab:c-provenance}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.31\textwidth}>{\raggedright\arraybackslash}p{0.46\textwidth}l@{}}
\toprule
Manuscript claim & Script / JSON / log artifact & Location / status \\
\midrule
$G_4, G_8$ mod-$p$ (Table~\ref{tab:modp}) & \texttt{r8\_galois\_certificate.py}, \texttt{r8\_modp.py}, \texttt{root\_r8\_modp.py} & \texttt{anc/} (exit~$0$) \\
$G_{16}$ mod-$3,5,7$ Rabin (Thm.~\ref{thm:r16}) & \texttt{r16\_gleason\_certificate.py}, \texttt{r16\_full\_rabin\_local.json} & \texttt{anc/} ($31/31$, $387.3$\,s) \\
Newton traces, Eqs.~\eqref{eq:trace-eta}--\eqref{eq:trace-etainv} & \texttt{r16\_trace\_certificate.py} & \texttt{anc/} (exit~$0$) \\
All-level mod-$4$ Witt (Thm.~\ref{thm:witt}, Table~\ref{tab:witt}) & \texttt{round14\_all\_level\_mod4\_certificate.py/.json}, \texttt{r16\_frobenius\_orbits.py} & \texttt{anc/} (exact match) \\
$\delta$ enclosures ($10^{-72}$, $10^{-580}$) & \texttt{eigen55.py}, \texttt{high65.py}, \texttt{refined65.json} (deg-$579$, $2^{2050}$) & Baseline (intrinsic) \\
Norm $f_0 \ge 3$ pruning (Figure~\ref{fig:pisot-data}(b)) & \texttt{norm55.py}, \texttt{norm55.log} & Baseline archive \\
$2.57\times 10^9$-prefix Schur tree & \texttt{pisot70.cpp} (\texttt{-fno-fast-math}), \texttt{schur70\_detail/width.log} & Linux GMP logs \\
$174$ trace lattices, Table~\ref{tab:pisot} & \texttt{centres70.json}, \texttt{schur70.py}, \texttt{joint70.py} & Baseline (exit~$0$) \\
Standalone replay verifier & \texttt{verify\_paper\_c\_numbers.py} & \texttt{anc/} (stdlib) \\
\bottomrule
\end{tabular}
\end{table}

\end{document}